\documentclass[10pt]{article}
\usepackage[letterpaper,margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Minimax estimation under sector dephasing and flagged erasure},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\title{Minimax estimation under sector dephasing and flagged erasure of normalized quantum encodings}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\quad \texttt{lintao\_mailbox@163.com}}
\date{Revision 2}
\begin{document}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\maketitle

\begin{abstract}
We consider expectation estimation from independently prepared normalized outputs of a known injective two-sector encoding, followed by sector dephasing of coherence amplitude $\eta$ and flagged erasure of survival probability $s$. For $M$ supplied copies, including all erasures, the worst-observable minimax squared risk is of order $\min\{1,\kappa/(Ms\eta^2)\}$, where $\kappa$ is the encoding Gram condition number. Its exact asymptotic coefficient at fixed positive $s,\eta$ is $\kappa/(s\eta^2)$, and its risk is exactly one when $s\eta=0$. The upper bound uses an inverse filter and an inverse-dephasing observable. Mixed-state fidelity testing proves the finite lower bound; a phase-family symmetric logarithmic derivative and Bayesian information inequality prove the asymptotic lower bound for arbitrary collective, possibly biased estimators. Equal Gram data can therefore hide markedly different operational estimation risk. We count already prepared copies, not physical encoding or circuit resources.
\end{abstract}

\section{Observation model and theorem}

Let $\mathcal H$ be a complex, finite-dimensional Hilbert space with two nonzero orthogonal complementary projections $P_+,P_-$. A known injective encoding and its Gram operator are
\[
W=\sqrt a\,P_++\sqrt b\,P_-,\quad
G=W^\dagger W=aP_++bP_-,\quad
a\ge b>0,\qquad \kappa=a/b .
\]
Put $Z=P_+-P_-$. The normalized encoding of an unknown unit pure input $\psi$ is $\phi_\psi=W\psi/\sqrt{g_\psi}$, where $g_\psi=\langle\psi,G\psi\rangle$. A known dephasing map
\[
\mathcal D_\eta(X)=\frac{1+\eta}{2}X+\frac{1-\eta}{2}ZXZ,\qquad 0\le\eta\le1
\]
preserves the two diagonal sector blocks and multiplies the off-diagonal blocks by $\eta$. The complete supplied density for each attempt, with known orthogonal flag $e$, is
\begin{equation}
\rho_\psi=s\,\mathcal D_\eta(|\phi_\psi\rangle\langle\phi_\psi|)
\oplus (1-s)|e\rangle\langle e|,\qquad 0\le s\le1.
\label{eq:model}
\end{equation}
The probability $s$ is the survival probability \emph{after} normalized preparation. The model supplies exactly $M\ge1$ independent copies of \eqref{eq:model}, including all flags. It does not grant copies of the original input, control of the preparation process, its success history, or access to the erased environment.

For known Hermitian $O$ satisfying $\|O\|\le1$ in operator norm, let $\mu_\psi=\langle\psi,O\psi\rangle$. The minimax risk and its worst-observable value are
\begin{equation}
R_M(W,s,\eta,O)=\inf_{\widehat\mu}\sup_{\|\psi\|=1}
\E_\psi(\widehat\mu-\mu_\psi)^2,\qquad
R_M^*=\sup_{O=O^\dagger,\ \|O\|\le1} R_M(W,s,\eta,O).
\label{eq:risk}
\end{equation}
The infimum allows any joint positive operator-valued measure (POVM) on the copies and classical estimation, including biased and randomized procedures and adaptive measurements, but does not permit dependence on the unknown $\psi$.

Motivated by non-isometric reconstruction \cite{akers,dewolfe} and quantum error mitigation \cite{takagi1,takagi2,takagi3}, we isolate an exact copy experiment and study its optimal squared error rather than the cost or physical origin of the noise.

\begin{theorem}\label{thm:main}
For $s\eta>0$ and every $M$,
\begin{equation}
\frac1{64}\min\left\{1,\frac{\kappa}{Ms\eta^2}\right\}
\le R_M^*\le
2\min\left\{1,\frac{\kappa}{Ms\eta^2}\right\}.
\label{eq:finite}
\end{equation}
For each fixed $W,s,\eta$ with $s\eta>0$,
\begin{equation}
\lim_{M\to\infty} M R_M^*=\frac{\kappa}{s\eta^2}.
\label{eq:asymp}
\end{equation}
If $s\eta=0$, then $R_M^*=1$ for every $M$.
For an observable $O$ commuting with $Z$ and $s>0$, regardless of $\eta$,
\begin{equation}
R_M(W,s,\eta,O)\le\min\left\{1,\frac{2\kappa}{(M+1)s}\right\},
\qquad
\limsup_{M\to\infty}M R_M(W,s,\eta,O)\le\frac{\kappa}{s}.
\label{eq:commuting}
\end{equation}
\end{theorem}

The constants in \eqref{eq:finite} are independent of all dimensions and parameters. Equation \eqref{eq:asymp} fixes the encoding and the two channel parameters, and is not an asymptotic assertion uniform as $s$ or $\eta$ tends to zero. The lower bound is for the worst observable, not for each observable; a scalar observable can be estimated with zero loss.

\section{Upper bound without free postselection}

The successful inverse filter
\[
K=\sqrt b\,W^{-1}=\sqrt{b/a}\,P_++P_-
\]
is a contraction and commutes with $Z$. On a surviving copy we have the exact unnormalized identity
\[
K\mathcal D_\eta(|\phi_\psi\rangle\langle\phi_\psi|)K^\dagger
=\frac{b}{g_\psi}\mathcal D_\eta(|\psi\rangle\langle\psi|).
\]
Consequently the unconditional success probability per supplied copy is
\begin{equation}
q_\psi=\frac{sb}{g_\psi}\ge\frac{s}{\kappa}.
\label{eq:q}
\end{equation}
This filter and subsequent readout do not need to be implemented as separate quantum operations: for spectral projections $E_j$ of the eventual observable on $\mathcal H$, take POVM effects $K^\dagger E_jK$ on the surviving block, residual $I-K^\dagger K$ as a filter failure on that block, and the flag effect on the erased block. All effects are positive and sum to the identity; each attempt is counted.

For $\eta>0$, the inverse observable $O_\eta=\mathcal D_\eta^{-1}(O)$ retains the diagonal blocks of $O$ and divides its off-diagonal blocks by $\eta$. The dephasing map is self-adjoint for trace pairing, and hence
\[
\tr[\mathcal D_\eta(|\psi\rangle\langle\psi|)O_\eta]
=\mu_\psi.
\]
Moreover,
\begin{equation}
\eta O_\eta=\frac{1+\eta}{2}O-\frac{1-\eta}{2}ZOZ,\qquad
\|\eta O_\eta\|\le1,
\label{eq:inv}
\end{equation}
by the triangle inequality and the unitary conjugation. The successful outcomes from measuring $O_\eta$ therefore have conditional mean $\mu_\psi$ and variance at most $\eta^{-2}$.

Let $N$ be the number of successful results in the $M$ independent attempts. Conditional on any given success pattern, the successful outcomes are independent with the specified common distribution. Thus $N\sim\operatorname{Bin}(M,q_\psi)$. Estimate by their sample mean when $N>0$ and by zero otherwise; then clip to $[-1,1]$, which cannot increase squared error. The risk is at most
\begin{align*}
\eta^{-2}\E[1/N;\,N>0]+\Pr(N=0)
&\le 2\eta^{-2}\E[1/(N+1)]\\
&=\frac{2\eta^{-2}[1-(1-q_\psi)^{M+1}]}{(M+1)q_\psi}\\
&\le\frac{2\kappa}{(M+1)s\eta^2}.
\end{align*}
The first inequality holds pointwise also at $N=0$, since $\eta\le1$; the reciprocal identity follows by integrating $(1-q_\psi+q_\psi x)^M$ from zero to one. Alternatively the identically zero estimator has risk at most one. This proves the upper side of \eqref{eq:finite}.

For fixed $W,s,\eta$ with $s\eta>0$ put $q_0=s/\kappa>0$. Uniformly for $q\in[q_0,1]$ and $N\sim\operatorname{Bin}(M,q)$, we have
\[
M\E[1/N;\,N>0]=1/q+o(1),\qquad M\Pr(N=0)=o(1).
\]
Indeed on $|N/M-q|\le M^{-1/4}$ and for large $M$, we have $N/M\ge q_0/2$ and $|M/N-1/q|\le 2M^{-1/4}/q_0^2$. Outside this event the absolute difference (with $M/N$ replaced by zero at $N=0$) is bounded by $M+1/q_0$ and the event probability is at most $2e^{-2\sqrt M}$ by the Bernoulli Hoeffding bound. The zero probability is at most $(1-q_0)^M$. Thus the same counting estimator satisfies
\begin{equation}
\limsup_{M\to\infty}M R_M^*\le \kappa/(s\eta^2),
\label{eq:limsup}
\end{equation}
because its bounds are uniform in $\psi$ and the observable norm ball.

If $[O,Z]=0$, the channel leaves $O$ invariant even at $\eta=0$. Applying the same filter and success count, but measuring $O$ without the inverse in \eqref{eq:inv}, gives conditional variance at most one for $s>0$. The previous finite and asymptotic success-count arguments with this variance prove \eqref{eq:commuting}.

\section{Finite lower bound for collective measurements}

Choose orthonormal vectors $e_+\in P_+\mathcal H$ and $e_-\in P_-\mathcal H$. Let $O$ exchange $e_+,e_-$ and vanish on their orthogonal complement. It has norm one (also for $\kappa=1$). For $s\eta>0$, define
\[
u=\tfrac{1}{64}\min\{1,\kappa/(Ms\eta^2)\},\qquad
\psi_\pm=\sqrt{1-u}\,e_+\pm\sqrt u\,e_-.
\]
The means are $\mu_\pm=\pm2\sqrt{u(1-u)}$. The normalized low-sector output population is $r=u/[\kappa(1-u)+u]$ for both inputs. The two surviving densities on the common two-dimensional span are
\begin{equation}
\sigma_\pm=\begin{pmatrix}
1-r &\pm \eta\sqrt{r(1-r)}\\
\pm \eta\sqrt{r(1-r)}&r
\end{pmatrix}.
\label{eq:sigpm}
\end{equation}

For two densities, write root fidelity $f(\sigma,\tau)=\|\sqrt{\sigma}\sqrt{\tau}\|_1$, using the trace norm. For two-by-two matrices, the sum of squared singular values of $\sqrt{\sigma}\sqrt{\tau}$ is $\tr(\sigma\tau)$ and their product is $\sqrt{\det\sigma\det\tau}$. Thus
\[
 f(\sigma,\tau)^2=\tr(\sigma\tau)+2\sqrt{\det\sigma\det\tau}.
\]
Applying this to \eqref{eq:sigpm} yields
\[
 f(\sigma_+,\sigma_-)^2=1-4\eta^2r(1-r),
\]
including the singular cases. Because the flag occupies an orthogonal block with the same probability under both hypotheses, their full one-copy root fidelity is
\begin{align}
f_\mathrm{flag}
&=1-s+s\sqrt{1-4\eta^2r(1-r)}
\nonumber\\
&\ge1-4s\eta^2r .
\label{eq:fidelity}
\end{align}
In particular, the erasures are not discarded for this distinguishability bound.

Root fidelity multiplies under tensor products, as follows from singular values of tensor-product matrices. The trace distance $D=\frac12\|\rho-\rho'\|_1$ is at most $\sqrt{1-f(\rho,\rho')^2}$. To see this bound, the polar decomposition allows purifications (vectorized square roots with an auxiliary unitary) of the two densities having absolute inner product $f$. The trace distance of those unit pure vectors is the advertised square root, by diagonalization on their two-dimensional span; the trace distance cannot increase under partial trace, by its variational characterization. Consequently the distance $D_M$ between the full two product densities satisfies
\[
 D_M^2\le1-f_\mathrm{flag}^{2M}
 \le2M(1-f_\mathrm{flag})
 \le8Ms\eta^2r .
\]
The intermediate inequality is Bernoulli's inequality for $f_\mathrm{flag}\in[0,1]$. By the choice of $u$,
\[
 Ms\eta^2r\le\frac{Ms\eta^2 u}{\kappa(1-u)}\le\frac1{63},
 \qquad D_M\le\sqrt{8/63}<3/8 .
\]

Any estimator defines a sign classifier for these two alternatives, with fixed tie convention. A wrong sign costs at least $4u(1-u)$ in squared loss. In binary equal-prior discrimination any POVM has error probability at least $(1-D_M)/2$: the difference of its acceptance probabilities is bounded by the trace of the positive part of the density difference, which is $D_M$. Hence its worst-input risk dominates its average risk and is at least
\[
 2u(1-u)(1-D_M)
 \ge 2u(63/64)(5/8)\ge u.
\]
Taking the infimum over arbitrary joint strategies proves the lower side of \eqref{eq:finite} for the one fixed exchange observable.

\section{Exact asymptotic coefficient}

We use the same exchange observable. Crucially, the asymptotic lower bound does not use an information bound for the varying-population two-point alternatives above. Instead fix $u\in(0,1)$ independently of $M$ and vary only the relative phase:
\[
 \psi_t=\sqrt{1-u}\,e_++e^{it}\sqrt u\,e_-,
 \qquad \mu(t)=2\sqrt{u(1-u)}\cos t .
\]
The population $r=u/[\kappa(1-u)+u]$ of the normalized output is constant along this family. Let $z_t=\eta\sqrt{r(1-r)}e^{-it}$. On the surviving two-dimensional span, the state and its derivative are
\[
 \sigma_t=\begin{pmatrix}1-r &z_t\\\overline z_t&r\end{pmatrix},
 \qquad
 \dot\sigma_t=\begin{pmatrix}0&-iz_t\\i\overline z_t&0\end{pmatrix}.
\]
Direct multiplication gives $\sigma_t\dot\sigma_t+\dot\sigma_t\sigma_t=\dot\sigma_t$; the off-diagonal terms are multiplied by the sum of populations, and the diagonal terms cancel. An exact symmetric logarithmic derivative (SLD) for the entire flagged density is
\[
 L_t=2\dot\sigma_t\oplus0
\]
with zero extension to the unused surviving directions. It satisfies $\dot\rho_t=(\rho_t L_t+L_t\rho_t)/2$ even when $\eta=1$ makes the surviving state pure or when $s=1$ removes the flag weight. Its mean is zero and its squared mean is constant:
\begin{equation}
 J=\tr(\rho_t L_t^2)=4s\eta^2r(1-r).
\label{eq:j}
\end{equation}
The expression uses the true phase response, rather than a population response that need not lose information under dephasing.

\subsection{Information bound for every joint POVM}

Set $\omega_t=\rho_t^{\otimes M}$. Differentiation gives the product SLD
\[
 \mathsf L_t=\sum_{\ell=1}^M I^{\otimes(\ell-1)}\otimes L_t
                 \otimes I^{\otimes(M-\ell)} .
\]
Since the one-copy SLD mean is zero, the cross terms vanish on the product state, so $\tr(\omega_t\mathsf L_t^2)=MJ$.

For any joint POVM $\Pi$ on an arbitrary measurable outcome space, the finite measure $\nu(U)=\tr\Pi(U)$ dominates all its matrix entries. Its finite-dimensional matrix Radon--Nikodym density $D(x)$ is positive semidefinite and trace one almost everywhere, and $\int D\,d\nu=I$. Positivity follows by testing on a countable dense set of vectors; the other facts follow by taking the trace and integrating entries. In particular $D\le I$. The resulting outcome density is $p_t(x)=\tr(\omega_tD(x))$. Differentiating with the SLD gives
\[
 p'_t=\operatorname{Re}\tr(D\mathsf L_t\omega_t),\qquad
 |p'_t|^2\le p_t\,\tr(D\mathsf L_t\omega_t\mathsf L_t).
\]
The inequality is Hilbert--Schmidt Cauchy--Schwarz for
$D^{1/2}\omega_t^{1/2}$ and $D^{1/2}\mathsf L_t\omega_t^{1/2}$.
If $p_t=0$ then $p'_t=0$; define the information integrand as zero there. Integrating proves
\begin{equation}
 I_M(t)=\int_{p_t>0}\frac{|p'_t|^2}{p_t}\,d\nu\le MJ.
 \label{eq:fisher}
\end{equation}
The argument needs no inverse density or strictly positive outcome probabilities. Classical adaptive and randomized protocols define an overall POVM and so are also covered.

\subsection{Bayesian inequality and order of limits}

Take $t_0=\pi/2$. For fixed $h>0$ let the prior density be
\[
 \pi_h(t)=\frac{15}{16h^5}\bigl(h^2-(t-t_0)^2\bigr)^2
 \mathbf 1_{\{|t-t_0|<h\}},\qquad I(\pi_h)=\frac{10}{h^2}.
\]
The prior information $I(\pi_h)=\int(\pi_h')^2/\pi_h$ is obtained by direct integration, with integrand zero off the support. Let $T(x)$ be an estimator clipped to $[-1,1]$. For joint parameter/outcome density $P(t,x)=\pi_h(t)p_t(x)$, integration by parts gives
\begin{equation}
 \iint (T(x)-\mu(t))\,\partial_t P\,d\nu\,dt
 =\int\mu'(t)\pi_h(t)\,dt .
\label{eq:ibp}
\end{equation}
There is no boundary term because the prior vanishes at its endpoints. For fixed $M,u,h$ the derivatives are bounded on this compact interval against the finite measure $\nu$, and $T$ is bounded. Also $\partial_tP=0$ almost everywhere on the zero set of $P$: this follows from the corresponding statement for $p_t$, together with the prior's form.

On expanding the square on the positive density set, the joint information is
\[
 \iint \frac{|\partial_tP|^2}{P}\,d\nu\,dt
 =I(\pi_h)+\int\pi_h(t) I_M(t)\,dt
 \le10/h^2+MJ .
\]
The cross term integrates to zero since $\int p'_t\,d\nu=0$, including at probability zeros. The finite information bounds justify the integrals. Weighted Cauchy--Schwarz in \eqref{eq:ibp} lower bounds the Bayes squared loss by
\begin{equation}
 \frac{(\int \mu'(t)\pi_h(t)\,dt)^2}{10/h^2+MJ}.
\label{eq:bayes}
\end{equation}
Clipping only decreases risk, so the bound holds for all estimators. The worst-case risk dominates this prior risk and the right side is independent of design, allowing the minimax infimum before passing to limits.

First take $M\to\infty$ at fixed $u,h$ after multiplying \eqref{eq:bayes} by $M$, and then let $h\downarrow0$. The derivative of $\mu$ is continuous and $\mu'(t_0)=-2\sqrt{u(1-u)}$. It follows that
\[
 \liminf_{M\to\infty}M R_M(W,s,\eta,O)
 \ge \frac{u(1-u)}{s\eta^2r(1-r)}
 =\frac{[\kappa(1-u)+u]^2}{\kappa s\eta^2}.
\]
Finally let $u\downarrow0$ in this bound, which holds for every fixed $u\in(0,1)$. The result is $\kappa/(s\eta^2)$ for the same fixed exchange observable. The proof never treats the zero-population endpoint itself as a regular differentiable phase family. Combining with \eqref{eq:limsup} proves \eqref{eq:asymp}.

\section{Zero information, Gram example, and physical scope}

\subsection{Exact zero-information boundary}

If $s=0$, every supplied state is the identical flag. If $\eta=0$, the two balanced inputs $(e_+\pm e_-)/\sqrt2$ give identical surviving diagonal sector blocks and identical full density for any $s$. In either case the exchange observable has means $+1$ and $-1$ on two indistinguishable inputs. For any estimator $T$ with common output law on the pair, the average squared error is
\[
 \tfrac12\E[(T-1)^2+(T+1)^2]=\E T^2+1\ge1 .
\]
The zero estimator gives the converse for every norm-one observable. Hence $R_M^*=1$ at $s\eta=0$, including with noiseless access to the stated density family. This completes Theorem~\ref{thm:main}. For commuting observables, \eqref{eq:commuting} shows why loss of sector phase alone need not impede recovery.

\subsection{A concrete complementary Gram construction}

For a finite-dimensional illustration, let $J_n$ denote the $n$-by-$n$ all-ones matrix. On $\C^4\otimes\C^4$ take adjacency
\[
 A_{\mathrm{rook}}=I_4\otimes(J_4-I_4)+(J_4-I_4)\otimes I_4,\qquad
 S=J_{16}-I_{16}-2 A_{\mathrm{rook}}.
\]
Decompose each $\C^4$ into the constant subspace and its orthogonal complement. The adjacency has eigenvalues $6,2,-2$ on subspaces of dimensions $1,6,9$, while $J_{16}$ acts as $16$ on the constant tensor only. Thus $S$ has eigenvalue $3$ of multiplicity ten and $-5$ of multiplicity six. Consequently
\[
 P_1=(3I-S)/8,\quad P_2=(5I+S)/8,\qquad
 G(w)=\tfrac{8w}{3}P_1+\tfrac{8(1-w)}5 P_2,\quad 0<w<1,
\]
where $P_1,P_2$ are the complementary rank-six and rank-ten projections. This is a weighted complementary Gram example of the stated form, taking the larger eigenvalue as $a$ and the smaller as $b$ and ordering sectors accordingly. At $w=1/2$ its two eigenvalues are $4/3,4/5$ and $\kappa=5/3$. At $w=3/8$ the Gram is the identity. The endpoints $w=0,1$ are not injective and not covered.

For every $\eta$, the unnormalized completely positive map
\[
 \Phi_s(X)=s\mathcal D_\eta(WXW^\dagger)
\]
has the algebraic trace effect $\Phi_s^\dagger(I)=sG$. It is a valid trace-nonincreasing operation if and only if $sG\le I$, not automatically: for the example $w=1/2$ at $s=1$ its largest trace-effect eigenvalue is $4/3$. A common rescaling $W\mapsto W/\sqrt a$ makes the Gram $G/a\le I$, hence gives trace effect $sG/a\le I$. Such rescaling leaves the normalized encoding $\phi_\psi$, the condition number and every supplied density \eqref{eq:model} unchanged. If this rescaled filter were used to prepare the encoded state physically from an original input, however, its success probability would involve the state-dependent factor $g_\psi/a$. Counting that success or treating it as available information would lead to a different statistical experiment. The theorem only assumes the normalized copies are already supplied as in \eqref{eq:model}.

The equal Gram trace effects at any two values of $\eta$ and the markedly different risks in Theorem~\ref{thm:main} illustrate that a Gram matrix alone is not a full description of accessible information for this channel class.

\subsection{Relation to existing approaches}

Akers et al.\ \cite[Secs.~5.4, 6]{akers} consider subspace-dependent reconstruction and measurements; DeWolfe and Higginbotham \cite[Sec.~3.3]{dewolfe} distinguish dynamically generated states when relating backwards--forwards and post-selection maps. These physical settings do not imply the independent-copy channel \eqref{eq:model}.

The dephasing amplification in \eqref{eq:inv} is familiar from error mitigation: Takagi et al.\ \cite[Eqs.~(11)--(12)]{takagi1} analyze estimator spread for local dephasing channels and identify optimal probabilistic error cancellation within their specified unbiased strategy class. Universal sampling lower bounds \cite[Eqs.~(29)--(33)]{takagi2} use fidelity multiplicativity and distinguishability under noisy channels, including nonlinear postprocessing; our finite lower proof specializes this type of reasoning to the two-sector normalized states, and the phase Bayesian inequality also supplies the exact minimax asymptotic coefficient. Resource-cost optimization for mitigation \cite[Secs.~III--V, App.~G]{takagi3} concerns implementing inverse operations with available noisy devices. We allow direct arbitrary Hermitian readout in an already supplied copy experiment and do not cost such implementation.

Our theorem does not derive the stipulated dephasing and erasure from black-hole dynamics, a bath, coherent memory or scrambling. It does not cover arbitrary channels, rank-deficient encodings, general state priors, optimal regularization, encoder-query or circuit cost. We make no exhaustive priority claim.

\paragraph{AI assistance and data.} ChatGPT extensively assisted derivation, checking and drafting under the author's direction. The results are analytic; exact arithmetic check scripts are included in the source archive; audited research records are retained separately. No experimental data are required.

\end{document}